\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,float,fancyhdr,xcolor}
\definecolor{link}{HTML}{125D69}
\definecolor{ink}{HTML}{183247}
\usepackage[colorlinks,linkcolor=link,citecolor=link,urlcolor=link]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Failure of finite-jet determination for a scalar-input system in dimension four},
 pdfauthor={Haibo Lu},pdfsubject={Small-time local controllability with a fixed input interval}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\reach}{\mathcal R}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\ssec}[1]{\subsection*{#1}}
\newcommand{\Cstar}{C_*}
\newcommand{\rT}{\mathfrak r(T)}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
 {\LARGE\bfseries\color{ink}Failure of finite-jet determination for a\\[4pt]
 scalar-input system in dimension four\par}
 \vspace{7pt}
 {\large Haibo Lu\par}
 {\small Shanghai Institute of Technology\par}
 \vspace{4pt}
 {\small 20 December 2026}
\end{center}
\begin{abstract}
A fixed polynomial system on $\R^4$ is small-time locally controllable (STLC) at the
origin with one measurable input in $[-1,1]$. Adding $\eps x^{2k}$ to its
last equation destroys STLC at the origin for every $k\ge1$ and $\eps>0$.
We give an explicit return path and a smooth differential inequality valid
for all measurable inputs. We also prove that the centered inradius is
comparable to $T^9\exp(-3456/(5T^2))$. The minimum number of constant
pieces needed to cover a neighborhood is of order $T^{-3}$ for arbitrary
values in the interval and of order $T^{-4}$ for its two endpoints.
\end{abstract}
\section{The finite-jet question}\label{sec:main}

For real analytic vector fields $X=(X_0,X_1)$ near $0\in\R^4$ with $X_0(0)=0$,
let $\reach_X(T)$ be the endpoints of absolutely continuous solutions of
\[
 \dot p=X_0(p)+uX_1(p)\quad\text{a.e.},\qquad p(0)=0,\qquad
 0\le t\le\tau\le T,
\]
with Lebesgue measurable $u$ taking values in $[-1,1]$ almost everywhere.
The system is small-time locally controllable (STLC) at zero if
$0\in\operatorname{int}\reach_X(T)$ for every sufficiently small $T>0$.
Waiting at zero with $u=0$ gives the same endpoints at time exactly $T$.
The input bound stays fixed as $T$ decreases.

Given an STLC pair $X$, does there exist $N=N(X)$ such that every analytic
pair $Y$ with the same input set and
\begin{equation}\label{eq:jet}
 D^\alpha Y_j(0)=D^\alpha X_j(0)
 \qquad (j=0,1,\ |\alpha|\le N)
\end{equation}
is STLC? Here the derivatives are in the state variables. We give a
negative answer. In coordinates $(x,c,y,z)$, put
\[
 \theta=\frac{1+u}{2},\qquad q=2x^2c+y,\qquad Q=\theta q^2 .
\]
Our fixed system is
\begin{equation}\label{eq:base}
 \boxed{\quad\dot x=u,\qquad \dot c=(1-u)x,\qquad
 \dot y=\theta xc,\qquad \dot z=Q-x^2y^2.\quad}
\end{equation}
Its polynomial fields are
\[
 X_0=(0,x,xc/2,q^2/2-x^2y^2),\qquad X_1=(1,-x,xc/2,q^2/2).
\]
Write $X^{k,\eps}=(X_0+\eps x^{2k}\partial_z,X_1)$.
All these systems have a drift equilibrium at zero and admit unique
solutions by successive integration on every finite time interval.

\begin{theorem}\label{th:main}
System \eqref{eq:base} is STLC at zero. Finite concatenations of the
values $-1,1$ suffice to cover a neighborhood of zero at time exactly $T$.
For every integer $k\ge1$ and every $\eps>0$,
\begin{equation}\label{eq:obstruction}
 \reach_{X^{k,\eps}}(T)\cap\{x=0\}\ \subset\ \{z\ge0\}
 \quad\text{if}\quad
 0<T\le \min\left\{\frac18,
 \left(\frac{6\eps}{(2k+1)2^k k!}\right)^{1/8}\right\}.
\end{equation}
The exclusion holds for all measurable inputs in $[-1,1]$.
\end{theorem}

For any prescribed $N$, take $k=\lfloor N/2\rfloor+1$ and $\eps=1$.
Then \eqref{eq:jet} holds for $Y=X^{k,1}$, while the entire negative
$z$-axis is missing in small time. The base pair is independent of $N$.

\ssec{Related results}
Agrachev \cite[questions (a)--(c)]{Agr} asked about finite jets, power-law
inner balls and a uniform switch bound for a finite family of fields.
For the fields $X_0\pm X_1$, Theorem~\ref{th:main}
at time $T/2$ meets his strict time bound and answers (a) negatively.
Kawski \cite[Open problems 1--2]{Kaw06}
asked about minimum-time H\"older regularity and finite jets for a fixed
control cube. Jafarpour \cite[Conjectures 1.1--1.2, Theorem 7.1]{Jaf}
formulated the jet and ball questions for analytic control-affine systems.
Under his Assumption 1 (complete dynamics for piecewise constant inputs
and the control cube), a ball of radius $CT^N$ transfers, possibly with
a smaller $C$, to systems with a common equilibrium and the same $N$-jet.

Jin's five-dimensional two-input example rules out a polynomial
inner-ball bound \cite[Theorem 1]{JinGrowth} and finite-jet stability
\cite[Theorem 1]{JinJet}. In the scalar family of Beauchard and Marbach
\cite[Proposition 1.21 and \S6]{BM}, controllability changes at a threshold
in a quartic coefficient. Jin varies it using a separately driven coordinate.
Lu \cite[Theorems 1.1--1.2]{Lu} proved finite-jet failure and logarithmic
inradius asymptotics in dimension four with two inputs. As in
\cite{JinJet,Lu}, we compare the loss with a power of the actual peak.
In \eqref{eq:base} one input drives
$x,c,y$ and turns off the positive cost on the return.

Kawski's example \cite[Claims 1--2]{Kaw} has the projected equations
\eqref{eq:moments} below. It rules out a uniform switch bound by restricting
sign changes of the input primitive. Our exclusion \eqref{eq:obstruction}
allows all measurable inputs. Sections~\ref{sec:paths}--\ref{sec:barrier}
prove Theorem~\ref{th:main} independently of Sections~\ref{sec:rates}--\ref{sec:sets}.

\section{An exact neighborhood for the fixed system}\label{sec:paths}

\ssec{Three elementary operations}
Call a path from zero a loop if its first three coordinates return to zero.
Given a path from zero on $[0,d]$ with $x(d)=0$, extend it by
\[
 u(t)=u(2d-t),\qquad
 (x,c,y)(t)=(-x(2d-t),c(2d-t),y(2d-t))\qquad (d\le t\le2d).
\]
The first three equations hold and the two halves join continuously.
The last velocity is unchanged by this reflection, so the resulting
loop has twice the height of the first half.

Under the dilation
\[
 t=b\sigma,\qquad x=bX,\qquad c=b^2C,\qquad y=b^4Y,\qquad b>0,
\]
the first three equations keep their form. The height increment is
\begin{equation}\label{eq:dilation}
 b^9(P-b^2 J),\qquad
 P=\int\theta(2X^2C+Y)^2\dd\sigma,\qquad J=\int X^2Y^2\dd\sigma .
\end{equation}
On any fixed loop this gives a continuous family of loop heights starting
at zero when the common time multiplier increases from zero to one.

Finally, use the polynomial coordinates
\begin{equation}\label{eq:moments}
 R=c+x^2/2,\qquad S=R^2-c^2/2-2y,\qquad
 \dot R=x,\quad\dot S=x^3.
\end{equation}
Differentiation gives the two identities, and $x,R,S$ determine $x,c,y$.
For a target $\xi=(x_*,c_*,y_*)$, subtract the contribution
$(x_*|x_*|/2,x_*^3|x_*|/4)$ of a final unit-speed ramp from $0$ to $x_*$
from the required $(R_*,S_*)$, leaving $(r,s)$. A triangular excursion
of $x$ from zero to $\operatorname{sgn}(v)\sqrt{|v|}$ and back at unit
speed contributes $(v,v|v|/2)$. Set
\[
 D=s-r|r|/2,\qquad w=-\operatorname{sgn}(D)\sqrt{|D|}.
\]
The excursions with parameters $r,w,w,-2w$ supply $(r,s)$, since the
last three supply $(0,-w|w|)$. Include the final ramp and discard any
zero durations. This steers to $\xi$ with at most nine constant pieces.
The duration $d(\xi)$ and height increment $H(\xi)$ satisfy, as $E=|\xi|\to0$,
\begin{equation}\label{eq:steer}
 d(\xi)=O(E^{1/4}),\qquad H(\xi)=O(E^{9/4}).
\end{equation}
Indeed $r,s,D=O(E)$, and on a path of duration $d$ the first three
coordinates are $O(d),O(d^2),O(d^4)$ by successive integration.
For targets in a fixed bounded set the duration and costs are bounded.

\ssec{A negative loop}
In the scaled variables of \eqref{eq:dilation}, first use $u=-1$ from
$X=0$ to $X=-4$, then $u=1$ up to $X=1$. On the second leg,
$C=-16$ and $Y=128-8X^2$. The two legs take nine units of scaled
time and arrive at $(1,-16,120)$, with cost
\[
 P_0=\int_{-4}^{1}(128-40X^2)^2\dd X=\frac{564160}{3}.
\]
To choose the next arc, use $X$ as the parameter and note that
$\Phi=Y-C^2/4$ must satisfy $\Phi'=XC$ whenever $X$ increases.
Writing $s=\log X$ gives the useful identity
\[
 2\frac{\mathrm d}{\mathrm ds}(\sqrt X\,\Phi)=\sqrt X\,(2X^2C+\Phi).
\]
We want $\sqrt X\,\Phi$ to grow linearly in $s$ while its derivative
stays bounded. At $X=1$ the startup fixes its value at $56$ and its
derivative at $12$. For $1\le X\le A=e^L$ this gives
\begin{equation}\label{eq:profile}
 \begin{aligned}
 \Cstar(X)&=-(16+6s)X^{-5/2},&
 \Phi(X)&=(56+12s)X^{-1/2},\\
 Y_*(X)&=\Phi(X)+\Cstar(X)^2/4,&
 p(X)&=\frac{\Cstar'(X)}{2X}=\frac{34+15s}{2X^{9/2}}.
 \end{aligned}
\end{equation}
Take $\mathrm d\sigma/\mathrm dX=1+2p$ and
$u=1/(1+2p)$. Then $0<u\le1$, $\theta\dd\sigma=(1+p)\dd X$ and
\[
 \Cstar'=2Xp,\qquad \Phi'=X\Cstar,\qquad
 Y_*'=X\Cstar+\Cstar\Cstar'/2=(1+p)X\Cstar .
\]
Thus a single admissible input traces the arc exactly.

The logarithmic terms cancel in the square. With
$B=(16+6s)^2e^{-9s/2}/4$ we have
\begin{equation}\label{eq:fg}
 f=\sqrt X\,Y_*=56+12s+B,\qquad
 g=\sqrt X\,(2X^2\Cstar+Y_*)=24+B .
\end{equation}
\begin{figure}[H]
 \centering
 \includegraphics[width=.92\linewidth]{figures/log-arc.pdf}
 \caption{The outward arc \eqref{eq:profile}. The state $f$ grows
 linearly up to an exponentially decaying term. The quantity $g$ in
 the cost stays bounded as the control approaches $1$.}
 \label{fig:arc}
\end{figure}
Using $1+t\le e^t$ gives $p\le17 e^{-7s/2}$ and $B\le64e^{-7s/2}$.
Every term of the excess over $576$ in $(1+p)(24+B)^2$ contains
a decaying factor. Including the startup gives
\[
 P=P_0+\int_0^L(1+p)g^2\dd s
 \le 576L+P_0+(18\cdot88^2-576)\frac27<576L+228000 .
\]
Return from $X=A$ to zero with $u=-1$. This keeps $Y=Y_*(A)$ constant
and adds nothing to $P$. The return alone gives
$J\ge A^3Y_*(A)^2/3\ge48A^2L^2$.

For $0<T\le1/8$ take $a=T/8$, $L=16/a^2\ge65536$ and $b=a e^{-L}$.
At the end of this half-path we have $X=0$ and the height is at most
\[
 b^9(576L+228000-48a^2L^2)=b^9(228000-192L)<-b^9 .
\]
Here $2\int_1^A p\dd X=\int_1^A \Cstar'/X\dd X\le16$. Reflect the
half-path to close the other two coordinates. The total duration is at most
$4a+48b\le T(1/2+6/(1+L))<2T/3$.

\ssec{Endpoint values and exact time}
Fix this half-path. On each interval $I$ of a finite partition replace the
control by $+1$ for time $\int_I\theta\dd t$ and $-1$ for the remaining
time. This preserves $x$ exactly at every mesh point. All these paths
lie in a common compact box by successive integration. Freezing the
fields at a common initial state on $I$ gives equal integrated velocities
and errors bounded by $C|I|^2$, using the bounds on the fields and first
derivatives. Propagation of initial error multiplies it by at most
$e^{C|I|}$, so the endpoint error is $O(\max |I|)$. A finite partition
preserves strict negativity and the exact joining condition $x=0$.
Reflect the approximated half to obtain the desired loop.

For a positive loop go to $x=-h$ at speed $-1$, return at speed $1$
and reflect. On the return $c=-h^2$,
$y=h^2(h^2-x^2)/2$ and $q=h^2(h^2-5x^2)/2$. Direct integration gives
height $4h^9/3-4h^{11}/105$ in time $4h$. Choose $h$ small enough that
the height is positive and $4h<2T/3$.

By time dilation the two families together cover $[-\rho,\rho]$ in
height for some $\rho>0$. For a sufficiently small target $(\xi,z_*)$,
\eqref{eq:steer} gives $d(\xi)<T/3$ and $|z_*-H(\xi)|<\rho$.
Use one loop of this prescribed signed height $z_*-H(\xi)$, then steer
to $\xi$. This works because the velocities are independent of $z$.
To fill any spare time $4l$, prepend the three pieces $+1,-1,+1$ taking
$x$ from $0$ to $l$, then $-l$, then $0$. On the outer pieces $c=0$ and
on the middle piece $c=l^2-x^2$, $\theta=0$. Thus $y=z=0$ throughout.
This proves the controllability assertion of Theorem~\ref{th:main}.

In fact any two points sufficiently close to zero can be joined in time $T$.
If $p$ is a trajectory of duration $d$, then $\mathcal J p(d-t)$ under
$u(d-t)$ is a trajectory for $\mathcal J(x,c,y,z)=(-x,c,y,-z)$.
Apply the result at time $T/2$ to the image of the initial point under
$\mathcal J$ and reverse that path with this reflection to reach zero.
Use the second half of the time to reach the final point.

\section{An exclusion for every measurable input}\label{sec:barrier}

\begin{lemma}\label{lem:smooth}
Suppose $x(0)=x(\tau)=0$, $\tau\le1/8$, and the trajectory of
\eqref{eq:base} starts at the origin. For its actual peak
$a=\max_{[0,\tau]}|x|>0$,
\begin{equation}\label{eq:smooth}
 z(\tau)\ge\int_0^\tau\!\left(\frac18 Q+a^4y^2\right)\dd t
       -\frac83\tau^3a^6\exp\!\left(-\frac1{2a^2}\right).
\end{equation}
No final condition on $c$ or $y$ is required.
\end{lemma}

\begin{proof}
Since $|\dot x|\le1$, we have $a\le\tau/2$. Fix the parameter
$\delta=a\exp(-1/(8a^2))$ along this path and define smooth functions
\begin{equation}\label{eq:smoothweight}
 U=\frac{1}{2+\frac12\log(1+x^2/\delta^2)},\quad
 D=-xU'=\frac{x^2}{x^2+\delta^2}U^2,\quad
 W=U-x^2/2,\quad F=-xWy^2.
\end{equation}
For $|x|\le a\le1/16$ we have $U^{-1}\le 3+1/(8a^2)\le1/(7a^2)$.
Thus $7a^2\le U\le1/2$ and $0\le W\le U$. The chain rule gives
$\dot F=-u(W-D-x^2)y^2-2\theta x^2 Wyc$. At a fixed state,
$Q-x^2y^2+\dot F$ is affine in $u$, with values
\begin{equation}\label{eq:two}
 \begin{cases}
 q^2-Wyq+D y^2,&u=1,\\
 (U-5x^2/2-D)y^2,&u=-1.
 \end{cases}
\end{equation}
The second is at least $a^2y^2$ since $D\le U^2\le U/2$.
When $|x|\ge\delta$, we have $D\ge U^2/2$, so the first is at least
$q^2/4+(D-W^2/3)y^2\ge q^2/4+U^2y^2/6$. For $|x|<\delta$,
the first is bounded below by
\[
 \tfrac12 q^2-\tfrac18 y^2
 \ge \tfrac18 q^2+\tfrac1{16}y^2-\tfrac32 x^4c^2,
\]
using $q^2/2-y^2/4+2x^4c^2=(2x^2c+y/2)^2$.
By affinity, the density on the full interval is at least
$Q/8+a^4y^2-2\delta^4c^2$. Integrate using $F(0)=F(\tau)=0$ and
$|c(t)|\le2at$ to obtain \eqref{eq:smooth}.
\end{proof}

The estimate with $a\le T/2$ gives the upper bound
$T^9\exp(-2/T^2)/24$ on the depth of the negative $z$-axis reachable
by the base system. The dependence on the actual $a$ yields a separate
statement for the perturbed system.

\begin{proof}[Proof of the exclusion in Theorem~\ref{th:main}]
For a fixed control the first three coordinates are unchanged.
If $a=0$ or $\tau=0$, the endpoint is zero. Otherwise take
$|x(t_*)|=a$. Since $t_*\ge a$ and $|x(t_*-s)|\ge a-s$ for $0\le s\le a$,
\[
 \int_0^\tau x^{2k}\dd t\ge\frac{a^{2k+1}}{2k+1}.
\]
Use $\exp(-1/(2a^2))\le k!(2a^2)^k$, $a\le\tau/2$ and
\eqref{eq:smooth}. The perturbed height satisfies
\[
 z_{k,\eps}(\tau)=z(\tau)+\eps\int_0^\tau x^{2k}\dd t
 \ \ge\ a^{2k+1}\left(\frac{\eps}{2k+1}-\frac{2^k k!}{12}\tau^8\right).
\]
In \eqref{eq:obstruction} the parentheses are at least
$\eps/(2(2k+1))$ for every $\tau\le T$.
\end{proof}

\begin{remark}[A constant input field]
In \eqref{eq:moments}, write $\widehat q(x,R,S)$ for $q$ with
$c=R-x^2/2$, $y=(R^2-c^2/2-S)/2$. Replace $z$ by
$Z=z-\tfrac12\int_0^x\widehat q(t,R,S)^2\dd t$, keeping $R,S$ fixed
in the integral. This polynomial change has a polynomial inverse.
It cancels the coefficient of $u$ in $\dot Z$, so the input field
becomes $\partial_x$. The perturbation remains $\eps x^{2k}\partial_Z$.
\end{remark}

\begin{remark}[Why the amplitude matters]
Under the smaller bound $|u|\le\rho<1$, set $\eta=(1-\rho)/2$.
For $F=-\eta xy^2$ one obtains
\[
 Q+\dot F=\theta(q^2-\eta yq)+(1-\theta)\eta y^2
 \ge \tfrac{\eta}{2}q^2+\tfrac{\eta^2}{2}y^2 .
\]
For sufficiently small time this absorbs $x^2y^2$. Thus even the base
system fails to be STLC under this smaller bound. For any prescribed
symmetric interval $[-B,B]$, $B>0$, replacing the input field in both
systems by $X_1/B$ gives the example for that interval.
\end{remark}

\begin{remark}[Brackets of bounded length]
Kawski \cite[discussion after Conjecture 1]{Kaw06} asks whether a
length bound for accessibility gives one for deciding STLC in the scalar
case. We use his verbal formulation with lengths \emph{at most} each bound.
In $(x,R,S,z)$ the projections of $X_1,X_0$ are $\partial_x$ and
$x\partial_R+x^3\partial_S$. Thus $[X_1,X_0]$ and
$B=\mathrm{ad}_{X_1}^3 X_0$ project to $\partial_R+3x^2\partial_S$
and $6\partial_S$, with $[A,B]=DB\,A-DA\,B$.
On $x=0$ both $B$ and $X_0$ are tangent and independent of $z$,
and $X_0=\tfrac12(R^2/4-S/2)^2\partial_z$.
Hence $[B,[B,X_0]]=9\partial_z$ there. Lengths $1,2,4,9$ give full
rank at zero. Yet for any fixed $l\ge9$, taking $2k>l-1$ preserves
all bracket values through length $l$ at zero, since they use only the
$(l-1)$-jet. By Theorem~\ref{th:main} these values cannot decide STLC.
\end{remark}

\clearpage
\section{Inradius and the number of constant pieces}\label{sec:rates}

We now quantify two properties of the fixed unperturbed system. Write
$b(T)$ for the supremum of the radii of open Euclidean balls centered at
zero in $\reach_X(T)$, and $d(T)$ for the supremum of $h\ge0$ with
$-h e_z\in\reach_X(T)$. Define
\begin{equation}\label{eq:R}
 \rT=T^9\exp\!\left(-\frac{3456}{5T^2}\right).
\end{equation}
For piecewise constant controls use the two classes
\[
 \mathcal U_1=\{-1,1\},\qquad \mathcal U_2=[-1,1].
\]
The index $r=1,2$ will also be the approximation order in
\eqref{eq:interp}. For at most $N$ constant pieces with values in
$\mathcal U_r$, let $B_{r,N}(T)$ be the centered inradius at time
\emph{exactly} $T$, and $D_{r,N}(T)$ the negative-axis depth in time
\emph{at most} $T$. Use zero for an empty supremum. In particular
$B_{r,N}(T)\le D_{r,N}(T)\le d(T)$. Adjacent equal values can be merged.

\begin{theorem}\label{th:rates}
As $T\downarrow0$,
\begin{equation}\label{eq:sharp}
 b(T)\asymp d(T)\asymp\rT .
\end{equation}
For each $r=1,2$ there are constants $c,C,C_0>0$, independent of
$T$ and $N$, such that for all sufficiently small $T$,
\begin{align}
 N<c T^{-2-2/r}&\quad\Longrightarrow\quad D_{r,N}(T)=0,\label{eq:none}\\
 D_{r,N}(T)&\le C\rT\exp\!\left(-\frac{c}{N^{2r}T^{4r+6}}\right)
 &&(N\ge1),\label{eq:upper}\\
 B_{r,N}(T)&\ge c\rT\exp\!\left(-\frac{C}{N^{2r}T^{4r+6}}\right)
 &&(N\ge C_0 T^{-2-2/r}).\label{eq:lower}
\end{align}
Here $\asymp$ means two-sided bounds by fixed positive multiples.
\end{theorem}

Consequently the minimum number of constant pieces has the following
orders. The second row holds for each sufficiently small fixed $\rho>0$.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Target at time $T$ & Values in $\{-1,1\}$ & Values in $[-1,1]$\\
\midrule
Some neighborhood of zero & $T^{-4}$ & $T^{-3}$\\
The ball $B(0,\rho\rT)$ & $T^{-5}$ & $T^{-7/2}$\\
\bottomrule
\end{tabular}
\end{center}
Indeed, in the second row $N^{2r}T^{4r+6}$ must be bounded below
by a positive constant depending on $\rho$, and a sufficiently large
constant suffices. These are counts of constant pieces. A variable
input such as the one in \eqref{eq:profile} can have few sign changes.

\ssec{Two ways of following the same arc}
We prove \eqref{eq:lower} first. Use the profile $\Cstar,\Phi$ in
\eqref{eq:profile}. Let $L\ge1$, $A=e^L$, and split $[0,L]$ into $n$
equal intervals of length $h=L/n\le1$. Write
$s_i=ih,\ X_i=e^{s_i},\ C_i=\Cstar(X_i)$ and $\Delta_i=C_{i+1}-C_i>0$.
In the scaled coordinates we go from each $(X_i,C_i)$ to
$(X_{i+1},C_{i+1})$ by the following controls.

\begin{itemize}
\item For $r=1$, take $u=1$ up to
$U_i=\sqrt{X_{i+1}^2+\Delta_i}$, then $u=-1$ back to $X_{i+1}$.
On the backward piece $\mathrm dC/\mathrm dX=-2X$, so the increase in
$C$ is exactly $\Delta_i$. The total change in $Y$ is
$C_i(X_{i+1}^2-X_i^2)/2+C_i\Delta_i/2$.
\item For $r=2$, take one constant value
\[
 p_i=\frac{\Delta_i}{X_{i+1}^2-X_i^2},\qquad
 u=\frac1{1+2p_i}.
\]
Then $C=C_i+p_i(X^2-X_i^2)$ and
$\mathrm dY/\mathrm dX=XC+(C^2/4)'$.
\end{itemize}

Call the forward portions over $[X_i,X_{i+1}]$ the main intervals.
On them write $C_h,Y_h$ for the scaled states. For $r=1$ the extra
trip from $X_{i+1}$ to $U_i$ and back is treated as a jump in $C_h,Y_h$
at the right node. Its duration and cost will be included.
For $r=2$ there are no such jumps. In either case the extra time
compared with unit speed is at most $\sum_i\Delta_i\le16$, since
\[
 2(U_i-X_{i+1})=\frac{2\Delta_i}{U_i+X_{i+1}},\qquad
 2p_i(X_{i+1}-X_i)=\frac{2\Delta_i}{X_{i+1}+X_i}.
\]

Choose the initial $Y$ by integrating its increments backwards from
$Y_h(A)=\Phi(A)$, after any final jump. The variable $Y$ does not enter
the first three velocities. To bound this initial datum, note that
$\Cstar$ is increasing and concave as a function of $X^2$ on $[1,\infty)$,
since its derivative in that variable is the positive decreasing function
$p(X)$ in \eqref{eq:profile}. The left constant and the linear interpolant
therefore both lie below $\Cstar$. On each main interval,
\begin{equation}\label{eq:interp}
 0\le\Cstar(X)-C_h(X)\le C h^r(1+s)X^{-5/2},\qquad s=\log X .
\end{equation}
Here and below $C$ in an inequality denotes a numerical constant.
Indeed the first two derivatives in $X^2$ have magnitudes bounded by
$C(1+s)X^{-5/2-2j}$ for $j=1,2$, and the mesh width in $X^2$ is at
most $C h X_i^2$. Also $\Delta_i\le C h(1+s_i)X_i^{-5/2}$ and
$p_i\le C(1+s_i)X_i^{-9/2}$.

The change in $Y_h$ is the integral of $XC_h$ plus a nonpositive
correction. The latter is $C_i\Delta_i/2$ at a jump, or the change in
$C_h^2/4$ on a linear piece. The sum of absolute corrections from $X$
onwards is bounded by a constant times $(1+s)^2 X^{-5}$, by monotonicity
of $C_h$ and $\sum_{j\ge i}\Delta_j\le|C_i|$. Integrating \eqref{eq:interp}
backwards using $\Phi'=X\Cstar$ gives
\begin{equation}\label{eq:Yapprox}
 0\le Y_h(X)-\Phi(X)
 \le C\big(h^r(1+s)X^{-1/2}+(1+s)^2X^{-5}\big).
\end{equation}
This holds on both sides of any node. In particular the starting triple
$(1,-16,Y_h(1))$ is uniformly bounded. Reach it by the nine-piece steering
of Section~\ref{sec:paths}, at bounded scaled time and cost.

\ssec{Cost of the discretization}
On the main intervals let $f_h=\sqrt X Y_h$,
$g_h=\sqrt X(2X^2 C_h+Y_h)$. Equations \eqref{eq:interp} and
\eqref{eq:Yapprox} yield
\begin{align}
 |g_h-24|&\le C\big(h^r(1+s)+(1+s)^2 e^{-9s/2}\big),\label{eq:gdiff}\\
 \int_0^L (g_h-24)^2\dd s&\le C(1+h^{2r}L^3).\label{eq:g2}
\end{align}
For the linear term one needs a better estimate than Cauchy--Schwarz.
On a main interval $2\,\mathrm df_h=g_h\dd s+\sqrt X C_h\dd C_h$.
For $r=1$ the jump in $2f_h$ is
$\sqrt{X_{i+1}}C_i\Delta_i$. For both constructions the total absolute
contribution of these corrections is at most
\[
 C\sum_i\sqrt{X_{i+1}}\,|C_i|\Delta_i
 \le C\sum_i h(1+s_i)^2e^{-9s_i/2}\le C .
\]
The last bound follows by comparison with the integral on $[0,\infty)$,
as does the bound with any fixed polynomial in $s_i$ and a strictly
decaying exponential. Since $f_h(L)=56+12L$ and $f_h(0)=O(1)$,
\begin{equation}\label{eq:g1}
 \int_0^L(g_h-24)\dd s=O(1).
\end{equation}
For $r=2$ the cost includes the additional density $p_i g_h^2$ on
the main intervals. Its integral is bounded by the estimate on $p_i$
and \eqref{eq:gdiff}. For $r=1$ the overshoot has log length at most
$\Delta_i/(2X_{i+1}^2)$. The outward part keeps $C$ fixed at $C_i$ and
$0<Y\le Y_h(X_{i+1}-)$, giving $|\sqrt X(2X^2 C+Y)|\le C(1+s_i)$.
The return has zero positive cost. The extra positive cost is therefore
bounded in this case too.

Return from $X=A$ to zero with $u=-1$, then reflect. On the first half,
including the initial steering, \eqref{eq:g2}--\eqref{eq:g1} give
\begin{equation}\label{eq:discretePJ}
 P\le576L+C(1+h^{2r}L^3),\qquad J\ge120 A^2 L^2 .
\end{equation}
For the second inequality, the main intervals have
$\mathrm d\sigma/\mathrm dX\ge1$ and $Y_h\ge\Phi>0$. Hence they contribute
at least
\[
 \int_1^A X(56+12\log X)^2\dd X
 =A^2(72L^2+600L+1268)-1268\ \ge\ 72 A^2 L^2 .
\]
The return contributes at least $48 A^2 L^2$.

\ssec{Choice of the mesh and time}
Use the physical scale $b_0=a e^{-L}$, where
\begin{equation}\label{eq:mesh}
 a=(1-T^2)T/4,\qquad L_0=\frac{24}{5a^2},\qquad
 L=L_0+K\left(1+\frac{L_0^{2r+3}}{n^{2r}}\right).
\end{equation}
First assume $L\le2L_0$ and $h\le1$. By \eqref{eq:discretePJ},
\[
 P-b_0^2J\le
 -120a^2L(L-L_0)+C\left(1+\frac{(2L_0)^{2r+3}}{n^{2r}}\right).
\]
Choose $K$ sufficiently large, independently of $n,T$, to make this
less than $-1$, using $120a^2 L\ge576$. Now take $n=\lfloor N/8\rfloor$.
For $N\ge C_0T^{-2-2/r}$, increasing $C_0$ if needed, the assumptions
on $L,h$ hold for all small $T$, since $n$ is then at least a large
multiple of $L_0^{1+1/r}$.

The reflected loop has at most $4n+O(1)$ pieces, height below $-2b_0^9$
and duration $4a+O(b_0)\le T-T^3/2$. The positive loop with $h=b_0$
in Section~\ref{sec:paths} gives height at least $b_0^9$. Time dilation
and \eqref{eq:steer} therefore cover the ball of radius $b_0^9/4$ at
time $T$. Indeed the steering takes $O(b_0^{9/4})=o(T^3)$ and changes
the height by $O(b_0^{81/4})=o(b_0^9)$. Steering and padding use at
most twelve more pieces, still within $N$. Finally
\[
 9L_0=\frac{3456}{5T^2}+O(1),\qquad
 b_0^9\ge c\rT\exp\!\left(-\frac{C}{N^{2r}T^{4r+6}}\right).
\]
This proves \eqref{eq:lower} and the lower bound in \eqref{eq:sharp}.

\section{A sharp bound for measurable controls}\label{sec:area}

Consider a trajectory of \eqref{eq:base} from zero in time $\tau\le T$
with $x(\tau)=c(\tau)=0$. We do not use $y(\tau)=0$. By
\eqref{eq:moments}, the two signed areas agree and satisfy
\begin{equation}\label{eq:area}
 \int_0^\tau x_+\dd t=\int_0^\tau x_-\dd t\le T^2/16,\qquad
 x_\pm=\max\{\pm x,0\}.
\end{equation}
Indeed one sign occupies time at most $T/2$. On each connected
component of that sign, of length $l$, the graph lies below a tent of
area $l^2/4$ in absolute value. Sum over components. On $x>0$ define
\begin{equation}\label{eq:V}
 B(t)=\int_t^\tau x_+(v)\dd v,\qquad V=\frac56 B-\frac{x^2}{12},
 \qquad m=\frac5{96}.
\end{equation}
The time needed to return to zero gives $B\ge x^2/2$. Therefore
\begin{equation}\label{eq:Vdiff}
 x^2/3\le V\le mT^2,\qquad \dot V=-(5+u)x/6 .
\end{equation}
The choice of $V$ makes $\dot V=-x$ at $u=1$ and $V-x\dot V\ge x^2$
at $u=-1$. These are the two terms needed to pay for the negative cost.

We always analyze a negative excursion in the reversed variables
\[
 \bar x(t)=-x(\tau-t),\quad \bar c(t)=c(\tau-t),\quad
 \bar y(t)=y(\tau-t),\quad \bar u(t)=u(\tau-t).
\]
The first three equations, the two integrands $Q,x^2y^2$, and
\eqref{eq:area} are preserved. The reversed path need not start with
$y=0$. On each excursion we use the orientation in which $x$ is positive.

\begin{lemma}[Cost at entry]\label{lem:entry}
Suppose an excursion from $x=\delta>0$ reaches $2\delta$ before it
returns to $\delta$. Starting at the entry time $t_0$, stop when
$\int_{t_0}^t\theta\dd v=\delta/2$, and denote this interval by $I$.
Then $x\in[\delta,3\delta/2]$ on $I$ and, with a numerical constant $C_e$,
\begin{equation}\label{eq:entry}
 \delta y(t_0)^2+\delta^5 c(t_0)^2
 \le C_e\left(\int_I Q\dd t+\delta^9\right).
\end{equation}
\end{lemma}

\begin{proof}
Write $v(t)=\delta^{-1}\int_{t_0}^t\theta\dd t'$ and $X=x/\delta$.
Since $\dot x\le\theta$, the stopping time exists and $1\le X\le1+v$.
Also $x-\delta=2\delta v-(t-t_0)\ge0$, so $|I|\le\delta$. Consequently
$c=c(t_0)+O(\delta^2)$ and
\[
 q=A+B_* H+O(\delta^4),\qquad A=y(t_0),\quad B_*=\delta^2 c(t_0),\quad
 H=2X^2+\int_{t_0}^t X\dd v.
\]
The bounds $2+v\le H\le2(1+v)^2+v+v^2/2$ give $H\le9/4$ for
$0\le v\le1/32$ and $H\ge19/8$ for $3/8\le v\le1/2$. These two sets
have $\mathrm dv$-measure $1/32$ and $1/8$, respectively, by absolute
continuity and monotonicity of $v$. The two averages of $H$ are bounded
and separated by at least $1/8$. Solving for $A,B_*$ from the averages
of $A+B_*H$ and applying Cauchy--Schwarz shows that
$A^2+B_*^2\le C\int_I(A+B_*H)^2\dd v$. Multiply by $\delta$ and
restore the uniform error.
\end{proof}

\ssec{Two weights}
Choose $\kappa>0$ sufficiently small, with
$\kappa<1/4$ and $\kappa C_e\le1/8$. We may decrease it further in
Section~\ref{sec:pieces}. Uniformly in $1/2\le\alpha\le1$, put
\begin{equation}\label{eq:scales}
 M=\alpha m T^2,\qquad U_T=M+T^4,\qquad
 \delta=2T\exp(4/\kappa-4/U_T),\qquad a_0=T/64.
\end{equation}
Take $T$ small enough that $2\delta<a_0$ and $U_T<\kappa$.
Select the components of $\{|x|>\delta\}$ on which $|x|$ reaches $a_0$.
Their union is $\mathcal I$. There are at most $T/(2(a_0-\delta))=O(1)$
such components. On each selected component, in the positive orientation,
use \eqref{eq:V} and for $\delta\le x\le T$ define
\begin{equation}\label{eq:weight}
 \frac1{U(x)}=\frac1\kappa+\frac14\log(x/\delta)
       +\frac14\min\{\log2,\log(x/\delta)\},\qquad
 D=U-M,\qquad W=D+\alpha V .
\end{equation}
Thus $U(\delta)=\kappa$, $U(T)=U_T$, $xU'=-\gamma U^2$ with
$\gamma=1/2$ below $2\delta$ and $1/4$ above it. We may use $1/4$
at equality, because $\dot x=0$ almost everywhere on a level set
of an absolutely continuous function. By \eqref{eq:Vdiff},
\begin{equation}\label{eq:D}
 0\le W\le U,\qquad D\ge T^4,\qquad
 U^2/2\le D^2+M^2\le(\kappa+m^2)D\le D.
\end{equation}

For $F_1=-xWy^2$, substitution of \eqref{eq:Vdiff} into the affine
expression $Q-\alpha x^2y^2+\dot F_1$ gives the endpoint values
\begin{equation}\label{eq:large}
 \begin{cases}
 (q-Wy/2)^2+(\gamma U^2-W^2/4)y^2,&u=1,\\
 [\alpha(V-x^2/3)+D-\gamma U^2]y^2,&u=-1.
 \end{cases}
\end{equation}
Both are nonnegative. By \eqref{eq:D} the density is bounded below
by $\theta(q-Wy/2)^2$ everywhere and by $Q/2$ when $x<2\delta$.
For the latter use $q^2-Wyq+U^2y^2/2\ge q^2/2$.

On the complement, $|x|\le a_0$. Use $F_0=-xW_0y^2$ from
\eqref{eq:smoothweight}, with $\delta_0=a_0\exp(-1/(8a_0^2))$ in
place of $\delta$ and $a_0$ as the bound on $|x|$. The pointwise proof
of Lemma~\ref{lem:smooth} gives
\begin{equation}\label{eq:outer}
 Q-x^2y^2+\dot F_0\ge-2\delta_0^4c^2 .
\end{equation}
The two scales satisfy
\begin{equation}\label{eq:matching}
 W_0(\delta)=O(T^2),\qquad T^5\delta_0^4=o(\delta^9).
\end{equation}
Uniformly in $\alpha$, we have
$\log(\delta/\delta_0)\ge(512-8/m)T^{-2}+O(1)$ and $2048>72/m$.

\ssec{Adding the estimates}
Write $I_j$ for the disjoint entry intervals of Lemma~\ref{lem:entry},
one per selected component. Use the orientation defined above for $W$
on each component, and set
\[
 P_\alpha=\int_{\mathcal I}\theta(q-Wy/2)^2\dd t,\quad
 J_*=\int_{\mathcal I}x^2y^2\dd t,\quad
 E_j=\int_{I_j}Q\dd t.
\]
Averaging the two estimates after \eqref{eq:large} gives the lower
bound $P_\alpha/2+\sum_jE_j/4$ for the integral of the modified density
on $\mathcal I$. To add \eqref{eq:outer}, the boundary contribution to
the lower bound at the entry of a positive component is
$F_1-F_0\ge-\kappa\delta y^2$. At the exit it is $F_0-F_1\ge0$ since
$W\ge\kappa-M>W_0(\delta)$ there. On a negative component the same
calculation holds in reverse time, as $F_0$ changes sign with $x$.
Equivalently use the negative of the reversed $F_1$ in forward time.
Lemma~\ref{lem:entry} absorbs each entry loss into $E_j/8+O(\delta^9)$.
The initial and final $F_0$ vanish. By $|c|\le2T^2$ and
\eqref{eq:matching}, the remaining error is $O(T^5\delta_0^4)=o(\delta^9)$.
Thus, with $C_1$ independent of the control, $\alpha$ and $T$,
\begin{equation}\label{eq:master}
 z(\tau)+(1-\alpha)J_*
 \ge \tfrac12P_\alpha+\tfrac18\sum_j E_j-C_1\delta^9.
\end{equation}

For $\alpha=1$, $\delta^9\asymp\rT$ since $36/m=3456/5$.
This proves $d(T)\le C\rT$ and completes \eqref{eq:sharp}.
For general $\alpha$ we also have
\begin{equation}\label{eq:alpha}
 \delta^9\le C\rT\exp\left(-\frac{36(1-\alpha)}{mT^2}\right).
\end{equation}
In fact $1/(m\alpha+T^2)\ge 1/m+(1-\alpha)/m-4T^2/m^2$
by $\alpha\ge1/2$.

\section{Lower bounds on the number of pieces}\label{sec:pieces}

The difference between the two exponents in Theorem~\ref{th:rates}
comes from the number of powers of $x$ present on a constant forward
piece. Use the positive orientation of Section~\ref{sec:area} and put
$f=\sqrt x\,y$ where $x>0$. We will consider only intervals on which
$F/2\le |f|\le F$ for some $F>0$.

\begin{lemma}\label{lem:power}
Let $r\in\{1,2\}$ and $u=v>1/2$ be constant with $v\in\mathcal U_r$.
Take $W=0$ or the weight \eqref{eq:weight} on a selected component.
In the latter case split the piece at $x=2\delta$ if necessary. On a
resulting interval of log length $l$ with $F/2\le|f|\le F$, one has
\begin{equation}\label{eq:coercive}
 \int\theta(q-Wy/2)^2\dd t\ \ge\
 c F^2\min\{l,l_*\}^{2r+1}
\end{equation}
for constants $c,l_*>0$ independent of the path and all sufficiently
small $T,\kappa$.
\end{lemma}

\begin{proof}
Let $s=\log(x/x_{\rm in})$ start at zero on this interval. Along it
\[
 c=c_0+\frac{1-v}{2v}x^2,\qquad
 y=y_0+\frac{\theta c_0}{2v}x^2+
        \frac{\theta(1-v)}{8v^2}x^4
\]
for constants $c_0,y_0$. For $r=1$ we have $v=1$, eliminating the
last power. Because $q=y+(2v/\theta)x\,\mathrm dy/\mathrm dx$,
\begin{equation}\label{eq:vander}
 f=\sum_{j=0}^r b_j e^{\lambda_j s},\qquad
 g=\sqrt x\,q=\sum_{j=0}^r a_j b_j e^{\lambda_j s},\qquad
 \lambda_j=2j+\tfrac12,\qquad a_j=1+4jv/\theta .
\end{equation}
The left side of \eqref{eq:coercive} is
$(\theta/v)\int_0^l H^2\dd s$ with $H=g-Wf/2$.
Set $B=\max_j|b_j|$, so $B\ge F/(2(r+1))$ by the value of $f$ at zero.

For $W=0$ the matrix from $b$ to $(H^{(i)}(0))_{0\le i\le r}$ is the
Vandermonde matrix $(\lambda_j^i)$ times the diagonal matrix of the
$a_j\in[1,9]$, with a uniformly bounded inverse. For \eqref{eq:weight}
the functions $W$ and their $s$-derivatives through order $r+1$ are
$O(\kappa+T^2)$ on the interval. Indeed $0\le W\le\kappa$,
$V_s=-(5+v)x^2/(6v)$, $U_s=-\gamma U^2$, and $\gamma$ is constant on
each side of the split. Use one-sided derivatives at the endpoints.
The perturbed matrix still has bounded inverse if $\kappa,T$ are small
enough. Thus
\[
 \max_{0\le i\le r}|H^{(i)}(0)|\ge c B,\qquad
 \sup_{0\le s\le\min(l,1)}|H^{(r+1)}(s)|\le C B .
\]
For $0<d\le\min(l,1)$ the $L^2(0,d)$ norm of the Taylor polynomial
through order $r$ is at least $c B d^{r+1/2}$. To see this, scale to
$[0,1]$ and use positivity of the fixed Gram matrix of
$1,t,\ldots,t^r$, with coefficients $H^{(i)}(0)d^i/i!$.
The remainder has norm at most $C B d^{r+3/2}$. Take $d=\min(l,l_*)$
with $l_*$ small enough to absorb it. This proves \eqref{eq:coercive}.
\end{proof}

\ssec{Growing from half the maximum}
Let an oriented interval start with $|f|=F/2$, end with $|f|=F$, and
stay between these values. Suppose on this interval
\begin{equation}\label{eq:growthassume}
 \int Q\dd t\le C T^2 F^2,\qquad
 \int\theta(q-Wy/2)^2\dd t\le C\beta T^2 F^2,\qquad 0<\beta\le1,
\end{equation}
where $W=0$ or the weight of a single selected component.
On the part $u\le1/2$, $\theta\le3/4$ and
\[
 \frac{\mathrm d}{\mathrm dt}f^2
 =\theta yq-(1-\theta)y^2
 \le \frac{\theta^2q^2}{4(1-\theta)}\le\frac34 Q .
\]
Thus this part contributes at most $CT^2F$ to the increase of $|f|$.
On the part $u>1/2$, the same identity yields
$\mathrm d|f|/\mathrm dt\le\theta |q|/(2\sqrt x)$. If the log lengths
of the constant pieces there, split as in Lemma~\ref{lem:power}, are
$l_i$ and $L_+=\sum_i l_i$, then $\int_{\{u>1/2\}}\theta\dd t/x
\le2L_+$. Cauchy--Schwarz gives
\[
 F/2\le CT^2 F+CT F\sqrt{L_+},\qquad L_+\ge cT^{-2}.
\]
Lemma~\ref{lem:power} and \eqref{eq:growthassume} exclude any
$l_i\ge l_*$ for small $T$ and give $\sum_i l_i^{2r+1}\le C\beta T^2$.
There are at most $2N$ intervals, so H\"older's inequality implies
\begin{equation}\label{eq:count}
 (2N)^{2r}\ \ge\ \frac{L_+^{2r+1}}{\sum_i l_i^{2r+1}}
 \ \ge\ \frac{c}{\beta T^{4r+4}} .
\end{equation}

\ssec{Necessity for any negative height}
If $z(\tau)<0$ and $x(\tau)=0$, then
$F=\max_{[0,\tau]}\sqrt{|x|}\,|y|>0$ and
\[
 \int_0^\tau Q\dd t<\int_0^\tau x^2y^2\dd t\le T^2 F^2 .
\]
Orient a sign component containing a maximum as before. The function
$|f|$ vanishes at its entering endpoint. Take the interval from its
last value $F/2$ before a maximum up to that maximum. Equation
\eqref{eq:growthassume} holds with $W=0$, $\beta=1$. This proves
\eqref{eq:none} by \eqref{eq:count}.

\ssec{Necessity at a prescribed depth}
Suppose also $c(\tau)=0$. Choose $0<\beta\le1/2$ and set $\alpha=1-\beta$.
Use the selected components and $\delta$ from \eqref{eq:scales}.
If $-z(\tau)>2C_1\delta^9$, then \eqref{eq:master} implies
\begin{equation}\label{eq:budget}
 \beta J_*>C_1\delta^9,\qquad
 P_\alpha+\sum_j E_j\le8\beta J_* .
\end{equation}
In particular $\mathcal I$ is nonempty. Set
$F=\max_{\overline{\mathcal I}}\sqrt{|x|}\,|y|$. Since
$\delta^9<\beta J_*/C_1$ and $J_*\le T^2F^2$, Lemma~\ref{lem:entry}
and \eqref{eq:budget} give
$\delta y^2\le C\beta T^2F^2$ at every oriented entry.
Thus $|f|<F/2$ there for small $T$.

We also need the first estimate of \eqref{eq:growthassume}. Integrate
\eqref{eq:outer} on the complement of $\mathcal I$. At each boundary,
$|F_0|\le C T^2 F^2$ by \eqref{eq:matching}. There are only boundedly
many boundaries, so
\[
 \int_{\mathcal I} Q\dd t
 \le z(\tau)+J_*+CT^2 F^2+CT^5\delta_0^4
 \le C'T^2 F^2
\]
by \eqref{eq:matching} and \eqref{eq:budget}. On a selected component
where the maximum is achieved, take the interval from the last $F/2$
to $F$. Both estimates \eqref{eq:growthassume} hold, the second by
\eqref{eq:budget}. It follows that
\begin{equation}\label{eq:imp}
 -z(\tau)>2C_1\delta^9\quad\Longrightarrow\quad
 N^{2r}\ge c_2/(\beta T^{4r+4})
\end{equation}
uniformly for $0<\beta\le1/2$.

Whenever a negative-axis point is reachable, \eqref{eq:none} already
gives $N^{2r}T^{4r+4}\ge c_3>0$. Choose
$\beta=\min(c_2,c_3)/(2N^{2r}T^{4r+4})$. Then the conclusion of
\eqref{eq:imp} is impossible. Consequently $-z(\tau)\le2C_1\delta^9$,
so \eqref{eq:alpha} gives \eqref{eq:upper} and completes the proof
of Theorem~\ref{th:rates}.\hfill$\square$

\section{Which input sets suffice?}\label{sec:sets}

Two consequences for \eqref{eq:base} clarify the role of the input interval.

\begin{theorem}\label{th:sets}
For any set $K\subset[-1,1]$, system \eqref{eq:base} with measurable
inputs taking values in $K$ is STLC at zero if and only if
$\{-1,1\}\subset\overline K$. In the affirmative case just two values
from $K$, possibly depending on $T$, suffice at time exactly $T$.
\end{theorem}

\begin{proof}
For necessity, let $x(\tau)=0$, $z(\tau)<0$, $\tau\le1/8$, and put
$a=\max|x|>0$. Define the two gaps
$\eta_+=\operatorname{ess\,inf}(1-\theta)$ and
$\eta_-=\operatorname{ess\,inf}\theta$. By \eqref{eq:smooth},
\begin{equation}\label{eq:energyK}
 H=\int_0^\tau\theta x^4c^2\dd t
 \le\tfrac12\int_0^\tau(Q+y^2)\dd t
 \le\tfrac43\tau^3a^2 e^{-1/(2a^2)}.
\end{equation}
Here $2x^2c=q-y$ and $a^4\le1/8$.

If necessary reverse time and change the sign of $x$ to view a peak
at $x=a$. This keeps $H$ and the two gaps unchanged. Take the interval
from the last $a/2$ before the peak to that peak, and the interval from
there to the next $a/2$. Assign a weight $\omega$ and number $d$
to each interval $I$ according to the table.
\[
 \begin{array}{c|cc}
 &\omega&d\\ \hline
 \text{upward crossing}&\theta&\eta_+\\
 \text{downward crossing}&1-\theta&1
 \end{array}
\]
In both cases $M=\int_I\omega\dd t\ge a/2$, since $u\le\theta$ and
$-u\le1-\theta$. On $I$ we have $\dot c=2(1-\theta)x\ge ad\omega$.
For $v(t)=\int_{\inf I}^t\omega\dd t'$ this implies
$|c(t)-c(s)|\ge ad\,|v(t)-v(s)|$. The variance identity gives
\[
 \int_I c^2\dd v\ge
 \frac1{2M}\iint_{I^2}|c(t)-c(s)|^2\dd v(t)\dd v(s)
 \ge\frac{a^2d^2 M^3}{12}.
\]
Since $x\ge a/2$ on both intervals and $\theta\ge\eta_-(1-\theta)$
on the descent, the two estimates give $1536 H\ge
a^9\max\{\eta_+^2,\eta_-\}$. Combining this with \eqref{eq:energyK} yields
\begin{equation}\label{eq:gaps}
 \max\{\eta_+^2,\eta_-\}
 \le2048\tau^3 a^{-7}e^{-1/(2a^2)}
 \le 2^{18}\tau^{-4}e^{-2/\tau^2},
\end{equation}
by monotonicity in $0<a\le\tau/2\le1/16$.
Any fixed positive gap thus rules out the negative axis in small time.

For sufficiency fix $T$ first. We choose a single pair $v_-<0<v_+$ in
$K$ close to $-1,1$ respectively and use it for every sufficiently small
target. In the two finite loops of
Section~\ref{sec:paths}, replace $\pm1$ by $v_\pm$ and divide each duration
by $|v_\pm|$ respectively. This preserves all $x$-nodes, so reflection
still closes the loops. Continuity preserves the signs and time slack. With
$D=(1/v_++1/|v_-|)/2$, a triangle to a signed peak $h$ contributes
$(Dh|h|,Dh^3|h|/2)$. Thus an area $r$ contributes cubic moment
$r|r|/(2D)$. After deducting the actual final ramp, the three triangles
with areas $w,w,-2w$ can supply any residual cubic moment $-w|w|/D$.
The steering time and height again tend to zero with the target.

To pad a duration $s\le T$, take $x$ through $0,l,-l,0$ with
$l=s/(4D)$. Both moments vanish by direct integration. Its height
tends to zero uniformly in $s\in[0,T]$ as the speeds approach the
endpoints, by continuity on this compact interval. Choose the two speeds
so this error is smaller than a quarter of the smaller original absolute
loop height and each new absolute height is at least half its original.
For each small horizontal target reserve its steering time, dilate either
loop by $\lambda\in[0,1]$, and pad the remaining time before it. The two
continuous height ranges agree at $\lambda=0$ and straddle a fixed
neighborhood of zero at $\lambda=1$. Steering last completes the proof.
\end{proof}

\paragraph{A fixed finite set of values.}
Fix a finite $K$ with $\{-1,1\}\subseteq K\subseteq[-1,1]$. Replace
$\mathcal U_1$ by $K$ in $B_{1,N},D_{1,N}$. Bounds
\eqref{eq:none}--\eqref{eq:lower} hold with $r=1$ and constants depending
on $K$. The constructions use only endpoints.
For necessity replace the cutoff $1/2$ by
$v_*=\max(\{1/2\}\cup(K\setminus\{1\}))<1$. For $u\le v_*$,
$\mathrm d(f^2)/\mathrm dt\le (1+v_*)Q/(4(1-v_*))$.
All faster pieces have $u=1$, so Lemma~\ref{lem:power} applies with $r=1$.
The order $T^{-3}$ thus requires intermediate values approaching $1$.

\section*{Declaration of AI use}
OpenAI GPT-6.3 Astra was used to assist with mathematical exploration,
manuscript preparation, and the accompanying Lean formalization.

\end{document}